\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,graphicx,xcolor,booktabs,fancyhdr}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal,
pdfauthor={Mack Grenfell},pdfsubject={Version 2. Research, proofs, code and writing by OpenAI Codex under the direction of Mack Grenfell. Model reviews by Claude Fable, Claude Opus and Gemini Neon.},
pdftitle={Cubic hypohamiltonian graphs of prescribed girth}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.8ex plus -1ex minus -.2ex}
{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{charcoal}}}
\makeatother

\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\wiring}{\hyperlink{wiring}{Figure~1}}
\newcommand{\xor}{\mathbin{\oplus}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Cubic hypohamiltonian graphs\\of prescribed girth\par}
\vspace{7pt}
{\large Mack Grenfell\hfill{\normalsize Version 2, 19 December 2026}\par}
\endgroup\vspace{10pt}
\noindent A graph is \emph{hypohamiltonian} if it has no Hamiltonian cycle but deleting
any one vertex leaves a Hamiltonian graph. We prove the following.
\begin{theorem}\label{main}
For every even integer $n\ge2^{64}$ and every integer
\[
       4\le g\le\log_2 n-\log_2\log_2 n-24
\]
there is a simple cubic hypohamiltonian graph on $n$ vertices of girth exactly $g$.
\end{theorem}
\begin{theorem}\label{small}
There is a simple cubic hypohamiltonian graph of girth eight on every even number of vertices from $124$ onwards.
\end{theorem}
\noindent Both theorems are proved in Lean 4.24. In particular every integer
$g\ge4$ occurs. Take $a=g+32$ and $n=2^{2a}$ in Theorem~\ref{main},
using $\log_2(2a)\le a+1$.

The case of cubic graphs of girth eight was left open in \cite[pp.~22--23]{grenfell}.
M\'a\v cajov\'a and \v Skoviera \cite{ms} obtained girth seven and cyclic
connectivity six. Our graphs have cyclic four-edge cuts. The question
of cyclic connectivity seven remains open. Theorem~\ref{small} and
the lower bound in \cite[Table~1]{gz} put the minimum order at girth
eight between $50$ and $124$.

The obstruction to a spanning cycle depends only on how many edges
enter each colour class of a piece. A deletion changes one balance or
one tree constraint. We can then join the pieces into a cycle, provided
they admit a short list of spanning path covers.

\section{Four bipartite pieces}\label{four}
A \emph{piece} is a simple bipartite graph with equal colour classes.
The ports $p_0,p_1$ have colour zero and $p_2,p_3$ colour one. They have
degree two and all other vertices have degree three. Write $ij$ for
a path joining $p_i,p_j$. A piece is \emph{flexible} if it admits
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item a spanning path between any two ports of opposite colours,
\item both $01\mid23$ and $02\mid13$ as pairs of disjoint paths covering the piece,
\item after deleting any vertex, a spanning path between the two ports of
the opposite colour.
\end{enumerate}
\noindent\raisebox{.323\linewidth}[0pt][0pt]{\hypertarget{wiring}{}}%
\includegraphics[width=\linewidth]{wiring.pdf}
\par\smallskip
{\small\noindent\textbf{Figure 1.} A number $i$ marks port $p_i$ of the adjacent piece.
White denotes colour zero, dark colour one. The two trees share $B_0$ and $B_1$.
Each $D_h$ belongs to one half.\par}

\newpage
\noindent Take four disjoint flexible pieces in order $B_0,D_0,B_1,D_1$.
In half $h$ the two centres are adjacent. Centre $r$ has leaves $(r,0)$
and $(r,1)$ from left to right. At $(r,c)$ join $D_h$ at colour
$r\xor c\xor(1-h)$ and $B_c$ at colour $r\xor hc$, where $\xor$ denotes
addition modulo two. \wiring{} specifies the individual ports. In particular
row $r$ uses $p_r,p_{r+2}$ of $D_h$. The graph is simple and cubic.

\begin{lemma}\label{assembly}
The graph is hypohamiltonian. Even without flexibility it is non-Hamiltonian.
\end{lemma}
\begin{proof}
Summing degrees on the two sides of a piece shows that a spanning
cycle uses equally many attachments of each colour, one or two by
connectivity. Contracting the pieces leaves a connected selection
of attachment and tree edges.

Call a selected edge from a leaf to a $B$-piece an exit. Each half has
two or four exits by parity and connectedness. If the centre edge is
selected, exactly one leaf per row omits its edge to the centre and
must use both remaining edges. With two exits these are the exiting
leaves. With four exits these two leaves are precisely those using $D_h$.
They must then have opposite $D_h$ colours, hence the same column.
The centres join the other two leaves, also in one column.

If the centre edge is absent, each leaf uses its centre and either
$D_h$ or its exit. Four exits would isolate $D_h$. Two exits in one row
would isolate the other row with $D_h$. We have proved that two exits
are in opposite rows, while four never allow passage from $B_0$ to $B_1$
within that half. To connect $B_0$ and $B_1$, one half must therefore
have two exits in different columns. Even degrees force the same in
the other half. Half zero sends different colours to the two $B$-pieces
and half one sends the same colour to both. Exactly one $B$-piece
receives two edges of one colour, contradicting balance.

\smallskip
After a deletion, seek a connected selection with degree two at
each surviving tree vertex. At each intact piece take the same number
of attachments of each colour, one or two. At a damaged piece take
both attachments of the colour opposite to the deleted vertex and
no others. Fill in allowed paths. If several circuits result, two meet
at a contracted four-edge piece by connectivity. Switching to the
other pairing joins them. Repeat until one circuit remains.

We use two selections in an intact half.
\emph{Two exits} may be any opposite-row pair in different columns.
Use the centre edge, omit the centre links to the exiting leaves and
use all four $D_h$ edges. \emph{Four exits} use the centre edge and
route one column through the centres and the other through $D_h$.
The first connects the columns after contraction. The second joins
the two exits in each column separately.

\emph{A deletion in $B_c$.}
In each half take two exits, choosing the row in column $c$ to give
the required opposite colour there. The other column receives different
colours because the row changes within each half and exactly one
column reverses its colour rule between halves.

\emph{A deletion in $D_h$.}
Use all four exits. Route the diagonal of the required colour through
$D_h$ and the other through the centres. Both routes join the columns.
Use four exits in the intact half. Each $B$-piece sees all four edges.

\emph{A centre or leaf deletion.}
Choose two exits in different columns of the same row in the damaged
half. In the other half the two complementary colours at the $B$-pieces
specify opposite rows, so the intact two-exit selection works.
For a deleted centre use the exits in its row, both centre links in
the other row, and all four $D_h$ edges. For a deleted leaf $(r,c)$
use both exits in row $1-r$. Keep the centre edge, the centre link
to $(r,1-c)$ and that to $(1-r,c)$. The two leaves of column $1-c$
use $D_h$, at opposite colours. These choices are connected after
contraction in every case.
\end{proof}

\newpage
\section{Girth eight at every even order from 124}\label{eight}
Take the incidence graph of the fifteen pairs of a six-set and its
fifteen partitions into three pairs. Delete the point $\{0,1\}$ and
the incident partition $01|23|45$ to obtain $P_{28}$. Two points
determine at most one partition. Three pairwise collinear points
are disjoint pairs in a common partition. Thus there are no $4$- or
$6$-cycles. Any path between ports closes through the deleted vertices
in at most three more edges, so its length is at least five.

The script \texttt{core/piece.py} reconstructs $P_{28}$ and checks the
covers and an octagon. Four copies give order $124$. In
\texttt{search/q124.edges} a shortest cycle is $28,25,31,13,32,18,29,12,28$.

\begin{proof}[Proof of Theorem~\ref{small}]
The catalogue \texttt{search/bags.json}, from \cite{hog} and the incidence
graph, gives flexible pieces $P_{28},P_{30},P_{32},P_{34}$ of girth eight. For each order $s$, Lean checks
four spanning paths, two pairings and $s$ deletion paths, giving $148$
covers. Python also checks the third pairing at each order, giving
$152$ covers, and computes the port distances. All are at least five
except in $P_{30}$, where the same-colour distances are four, the
distances for $02,13$ are seven and those for $03,12$ are three.

Call a piece \emph{wide} if its port distances are at least five.
We can enlarge any wide flexible piece $P$ of girth eight by $26$ vertices.
Take a fresh $P_{28}$ and remove its adjacent nonports $u=12$ of colour
zero and $v=20$ of colour one, in catalogue numbering. Join the former
neighbours $4,24$ of $u$ to $p_0,p_1$ of $P$ and $8,16$ of $v$ to
$p_2,p_3$, respectively. Keep the four outer ports.

Lift a cover of the outer $P_{28}$. If it uses $uv$, replace the segment
through $u,v$ by a spanning path in $P$. Otherwise use $01\mid23$ in $P$
to reconnect each pair of neighbours. This works also for a deletion in
the outer part, since deleting a neighbour forces $uv$. For a deletion
inside $P$ take the outer cover deleting the vertex of $\{u,v\}$ of
the same colour. Replace the other vertex by the path in the damaged $P$.

Each passage through $P$ takes at least $1+5+1=7$ edges in place of
a walk of at most three through $u,v$. Thus the new piece is wide.
A cycle with one passage needs another edge since the neighbours are
distinct. Two passages already exceed eight. The outer part retains
the octagon $0,4,13,22,9,23,15,5,0$ in the original catalogue numbering.

Write $n=124+26k+2r$ with $0\le r\le12$. Start $B_0$ at order $28+2x$,
where $x=0$ for $r\le9$ and $x=3$ otherwise. Distribute $r-x$ increments
of two among $D_0,B_1,D_1$, filling each from order $28$ up to $34$ in
turn. Enlarge $B_0$ exactly $k$ times.

Lemma~\ref{assembly} applies. A cycle visiting pieces at least twice
uses at least six internal and four attachment edges. A single visit
requires an outside return of length at least four. Equality requires
two leaves of the same row in a $D$-piece, hence ports $02$ or $13$.
Every such cycle has length at least eight. The trees have no cycle,
and $D_0$ supplies an octagon.
\end{proof}

\paragraph{A limit of this construction.}
A piece of girth at least eight needs at least $28$ vertices. If there
are $m$ vertices per colour, count paths of length three starting in
colour zero by their middle edge. Writing $e$ for the number of edges
between ports gives
\[
 12m-24+e=\sum_{uv\in E}(\deg u-1)(\deg v-1)\le m^2-3m+2 .
\]
The endpoints are nonadjacent, and two such paths with the same ends
would give a cycle of length at most six. Hence $(m-13)(m-2)\ge e$.
We have $m\ge2$ by the ports, and $m=2$ forces a square. Thus
$m\ge13$. At $m=13$ every port would see all $13$ opposite vertices
within three steps, but it sees at most $2+8=10$. Hence $124$ is
minimal within this assembly.

\section{Rings of even cycles}
For higher girth we construct flexible pieces with large port distances.
Take $t\ge3$ disjoint layers. Each is a $2m$-cycle in the order
$L_i,R_i,L_{i+1},R_{i+1},\ldots$ with indices modulo $m\ge5$.
A link matches all $L$ vertices to all $R$ vertices of the next layer,
including the last-to-first link. The ring $Q$ is simple, cubic and bipartite.

Each layer can carry $k$ disjoint paths from $k$ specified incoming $R$
vertices to outgoing $L$ vertices, together covering the layer, for
$1\le k\le4$. Cut all $R_iL_i$ at the chosen indices, or all $R_iL_{i+1}$
there. These \emph{uniform cuts} preserve the set of indices or shift it by
one. A path need not end at the index of its own cut.

A strip consists of consecutive layers with their outgoing links.
It is \emph{universal} if for $k=1,2,3$ it can take any ordered $k$
distinct inputs to any ordered $k$ distinct outputs in the specified
order using uniform cuts and links. Extra layers at either end preserve
universality. Each fixed cut rule acts bijectively on ordered inputs,
since the output set determines the input set and the paths determine
the correspondence. Boundary links merely relabel positions.

\begin{lemma}\label{ring}
For $m\ge5$ fix the first layer as the root layer. If the rest of the ring splits
into two consecutive universal strips, deleting $R_a,L_a$ in the root
layer gives a flexible piece for every $a$.
\end{lemma}
\begin{proof}
Write $p_0=L_{a+1}$ and $p_3=R_{a-1}$ in the root layer.
Let $p_1$ be the previous layer's $L$ matched to $R_a$, and $p_2$ the
next layer's $R$ matched from $L_a$. Thus $L$ has colour zero.

For the intact covers relabel the root layer so that $a=0$. The part
left in it is the path from $p_0=L_1$ to $p_3=R_{-1}$. Together the two strips form one universal strip. The table gives any further cut in this path and
the routes to take around the strip. A route from $p_2$ starts at the neighbour of the deleted $L_0$.
A route to $p_1$ stops just before the deleted $R_0$. Thus we can use
the ordinary strip routes and drop any missing end edges.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Cover & Further cut & Routes around the strip\\
\midrule
$02$ & None & $p_2\to p_3$\\
$13$ & None & $p_0\to p_1$\\
$12$ & None & $p_2\to p_3,\quad p_0\to p_1$\\
$03$ & $R_1L_1$ & $L_1\to R_1$\\
$01\mid23$ & $R_1L_1$ & $p_2\to R_1,\quad L_1\to p_1$\\
$02\mid13$ & $R_1L_2$ & $p_2\to R_1,\quad L_2\to p_1$\\
\bottomrule
\end{tabular}
\end{center}
In the fourth row the cut isolates $L_1$, which the route reconnects
through $R_1$. In the last row the cut leaves paths $p_0$ to $R_1$ and $L_2$ to $p_3$,
so the two prescribed routes give precisely the required pairing.

For a deletion in the piece, delete that vertex and the opposite-colour
root in $Q$. It suffices to find a Hamiltonian cycle after these two
deletions. The remaining root then has degree two, and removing it
gives the required spanning path. When both holes are in the root
layer, one or two paths remain there, each with opposite-colour ends.
The complementary strip closes them into one cycle.

Otherwise let $U$ run forward from the layer missing $R_i$ to the
layer missing $L_j$, and $V$ forward from the latter back to the
former. Exclude both damaged layers. An empty interval means just a
link. One hole is in the fixed root layer, so at most one of the two
universal strips meets the other hole. Hence $U$ or $V$ is universal.

\newpage
\paragraph{When $U$ is universal.}
Use one path on $V$ with fixed uniform cuts. This gives a bijection
from a starting $L_q$ to the finishing $R_p$. Choose
$q\notin\{j-1,j\}$ with $p\notin\{i,i+1\}$, excluding at most four
choices. In the layer missing $R_i$ cut $L_pR_p$, giving paths with
ends $(L_{i+1},L_p)$ and $(R_p,L_i)$. In the layer missing $L_j$
cut $R_qL_q$, giving $(R_j,L_q)$ and $(R_q,R_{j-1})$.
The path through $V$ thus completes a connection from $L_i$ to $R_j$. Route $U$ from
$(L_i,L_{i+1},L_p)$ to $(R_q,R_j,R_{j-1})$ in that order. The result
is one circuit.

\paragraph{When $V$ is universal.}
Use four paths through $U$ with fixed uniform cuts of the first kind.
The index map $\sigma$ of the links carries the input \emph{set} to the
output set. Start with four indices containing
\[
            \{i,i+1\}\cup\sigma^{-1}\{j-1,j\}.
\]
In the layer missing $R_i$ write $L_p,L_q$ for the extra two selected
positions in order from $L_{i+1}$ to $L_i$. Cutting $L_pR_p,L_qR_q$
pairs $L_{i+1}$ with $L_p$. Cutting $R_{p-1}L_p,R_{q-1}L_q$ instead
pairs $L_q$ with $L_i$. Each choice leaves two paths from the other
selected positions to two inputs from $V$.

At the far end write $R_r,R_s$ for the extra two positions in order
from $R_j$ to $R_{j-1}$. Cut $R_rL_r,R_sL_s$. This pairs
$R_s$ with $R_{j-1}$ and leaves two paths to $V$. Of the two starting pairs,
choose one whose image under the \emph{actual path bijection} through
$U$ differs from this far pair. A closed component would require equality
of the two pairs, so there are just two paths with four ends at $V$.
If both paths go through, use the pairing through $V$ that joins them.
If each has both ends on one side, either pairing works.
\end{proof}

\section{Routing under the girth constraint}\label{routing}
\paragraph{Completing a link.}
Let $g\ge4$, $m\ge1024\cdot2^g$, and $D=3\cdot2^g$.
In a simple subcubic graph take two disjoint sets of $m$ vertices of
degree at most two. First insert up to two prescribed disjoint edges
between the sets, keeping the graph simple. Call the result the base
graph. A completion to a perfect matching between the sets is \emph{safe}
if the graph stays simple and no cycle of length less than $g$ is
created beyond those in the base graph. Keep prescribed pairs fixed.
Each ball of radius $g$ has at most $1+3(2^g-1)<D$ vertices.

Set the prescribed pairs aside. In the remaining bijection distinguish
pairs already added from pairs held in reserve. Initially all are in
reserve and the bijection is arbitrary. For a reserve pair $ab$, choose
a pair $cd$ with $c$ on the side of $a$ and both ends farther than $g$
from $\{a,b\}$ in the current graph. At most $2D$ pairs meet the two
balls, while $m-2>2D$.

Exchange partners. If $cd$ was in reserve, add $ad$ and reserve $cb$.
Otherwise remove $cd$ and add both $ad,cb$. A short cycle using just
one new edge is excluded by distance. One using both needs either
an old path between the distant sets $\{a,b\},\{c,d\}$ or an old
$c,d$ path avoiding $cd$. The latter has length at least $g-1$, since
$cd$ belonged to a safe partial matching. Each step adds one pair
to the matching and preserves safety.

\paragraph{A conditional probability bound.}
For a link without prescriptions take the uniform distribution on all
such safe matchings. Given any feasible exposure of at most six pairs,
the conditional probability of any particular further pair $ab$ of
unexposed vertices is at most
\[
                (m-2D-7)^{-1}\le 1.01/m.                         \tag{1}
\]
From each completion containing $ab$ and the exposed pairs, remove
$ab$ alone for the distance test. At least $m-2D-7$ unexposed pairs
$cd$ pass. Each switch is safe and preserves the exposures.
The new partners of $b,a$ recover $c,d$ and the original matching.
Counting these distinct images proves (1) in either direction.

\paragraph{Ordered tuples.}
Fix $1\le k\le3$. Let $\Omega$ be the ordered $k$-tuples of distinct
indices, $N=|\Omega|$. A tuple lists the positions of $k$ labelled paths.
Each uniform cut gives a permutation $f_0$ or $f_1$ of $\Omega$.
Indeed the output set determines the input set, and the actual paths
determine the assignment of labels bijectively. The underlying set is
unchanged for $f_0$ and translated by $1$ for $f_1$. Hence
$\rho=f_0^{-1}f_1$ translates the set by $1$, with a possible reordering.
Let $\pi$ be a safe random link to the next layer, acting coordinatewise.
For any fixed $X\in\Omega$ and $T\subseteq\Omega$ of size at most $N/2$,
\[
         \Pr\bigl[\pi^{-1}\rho^{\pm1}\pi(X)\in T\bigr] \le 2/3.    \tag{2}
\]
To see this, expose $\pi(X)$. The chance that any two images are
consecutive modulo $m$ is at most $6(1.01)/m$ by (1). Otherwise the
$k$ entries of $\rho^{\pm1}\pi(X)$ are distinct and outside the exposed
set. Expose their preimages in order. Incompatible assignments have
probability zero. Otherwise each step has at most $2k-1\le5$ earlier
exposures, so (1) bounds the probability of a given tuple by $(1.01/m)^k$.
Since $|T|\le m^k/2$, the total probability is at most
\[
     \frac{6(1.01)}m+\frac{1.01^k}2 \le \frac23 .
\]

\paragraph{Growth of reachable sets.}
Sample each new link uniformly among safe completions given the
graph so far. The past consists of the earlier links. After a layer let $S$ be the nonempty set reachable from one particular
ordered input by the choices so far, $s=|S|$. Across a random link and
the next layer, the new set is $f_0\pi S\cup f_1\pi S$. Write its size
as $s+\Delta$. Then
\[
 \Delta=|(\pi^{-1}\rho\pi)S\setminus S|,\qquad
 \mathbb E[\Delta\mid\text{past}]\ge\tfrac13\min(s,N-s).
\]
For $s\le N/2$ sum (2) over $X\in S$ with $T=S$ and count escapes.
For $s>N/2$ count escapes from the complement instead. A permutation
moves the same number across a cut in each direction. With $V(s)=(N-s)/s$
the bound $\Delta\le s$ gives
\[
 V(s)-V(s+\Delta)=\frac{N\Delta}{s(s+\Delta)}
 \ge\frac{N\Delta}{2s^2},\qquad
 \mathbb E[V(s+\Delta)\mid\text{past}]\le\tfrac56 V(s).
\]
Indeed $\min(s,N-s)\ge s(N-s)/N$, so the expected decrease is
at least $V(s)/6$. The same link serves all three values of $k$.

There are at most $3m^3$ inputs, each with potential at most $m^3$.
At each step choose a link for which the sum of the potentials is at
most its conditional mean. After $\lceil60\ln m\rceil$ transitions the
sum is bounded by
\[
     3m^6(5/6)^{\lceil60\ln m\rceil} \le 3m^{-4}<m^{-3},
\]
since $60\ln(6/5)>10$. A positive term is at least
$1/N\ge m^{-3}$, so all terms vanish. Finish with any safe outgoing
link. We have a universal strip of $b=1+\lceil60\ln m\rceil$ layers.

\paragraph{Closing the ring.}
Assume $t\ge3b+3$. Start with all layer cycles and two prescribed
edges from the root layer to the next. Complete the first link safely.
Build two consecutive universal strips of $b$ layers each, always
conditioning on the links already chosen. Add all remaining layers to
the second strip, using arbitrary safe links through the last-to-first
link. Only $1+2b$ layers are needed here. We retain $t\ge3b+3$ to
match the sufficient bound in \texttt{CubicRing.large\_piece}. Every
cycle shorter than $g$ was present before the first completion.

\newpage
\section{Prescribing girth and order}
\begin{proof}[Proof of Theorem~\ref{main}]
For $g\ge6$ use the construction of Section~\ref{routing} in all four rings, allowing
their widths and lengths to differ. Put $d=\lfloor(g-4)/2\rfloor$.
Prescribe the edges from $L_0,L_1$ in the root layer to $R_0,R_d$,
respectively, in the next. The two short arcs have lengths $2$ and
$2d$, giving a cycle of length $2d+4$. All other cycles at this stage
are longer than $g$, since $m\ge1024\cdot2^g$. Complete the links
at threshold $g$.

\paragraph{Even $g\ge6$.}
The prescribed cycle has length $g$. Remove $R_2,L_2$ in the root
layer, leaving it intact. A path between distinct ports closes through
one or both removed roots with at most three further edges, so its
length is at least $g-3$.

\paragraph{Odd $g\ge7$.}
The prescribed cycle has length $g-1$ and is the only one shorter
than $g$. Remove $R_0,L_0$ in the root layer. This breaks the short
cycle, leaving a path of length $g-4$ from $p_0=L_1$ in that layer
to $p_2=R_0$ in the next. Again closing through the roots shows that
no port distance is smaller than $g-4$. In both parity cases Lean
uses the common lower bound $g-1$ on ring girth before root removal.

\paragraph{Cycles meeting a tree.}
In both cases Lemma~\ref{ring} gives flexibility. Each piece has girth
at least $g$ and all port distances are at least $g-4$. To see what
happens on assembly, count a cycle's maximal paths inside pieces. Suppose it uses at
least one attachment edge. With one such path it must return between
distinct leaves of one tree, using at least four outside edges. With
$j\ge2$ paths it uses at least $2j$ attachment edges, even when two
successive paths share a leaf. Its length is then at least
$j(g-4)+2j\ge2g-4\ge g$. The trees alone have no cycle.
For equality use $D_0$. It contains the required cycle in the even
case. In the odd case close its $02$ path through the two leaves
and centre of row zero.

\paragraph{Girths four and five.}
Start all four pieces as for $g=8$. Modify only $D_0$, once for girth
five and twice for girth four. In each step let $u=p_0,w=p_1$.
First take $v=p_3,z=p_2$. For the second step take $v=p_2,z=p_3$
in the new numbering. Add vertices $x,y$ of colours zero and one
and the edges $xv,xy,yu$. The new port order is $(x,w,y,z)$.

For the spanning path from $x$ to $y$ use an old spanning path from
$v$ to $u$. For $x$ to $z$ start $xyu$ and for $y$ to $w$ start $yxv$.
For $w$ to $z$ join the old cover $uw\mid vz$ through $uyxv$.
Deleting $x$ or $y$ needs just one old spanning path and the surviving
attachment. After an old deletion of colour zero, prepend $yxv$ to
the damaged path from $v$ to $z$, identifying the common end. Colour
one is symmetric.

For the new pairing $xw\mid yz$, extend the old $uz\mid wv$ by
$xv,yu$. For $xy\mid wz$, take the edge $xy$ and an old spanning
path. Extending $uw\mid vz$ by $xv,yu$ also gives $xz\mid wy$.
Thus $uz\mid wv$ is available at both steps. It is the original
$02\mid13$ at the first step. The extra $03\mid12$ obtained then
supplies it for the second.

After the first step the edge $xy$ closes through row zero to give
a pentagon. Any new internal cycle uses $uyxv$ and at least five
old edges by the even case. The weaker bound of three old edges
from the formal port inequalities already suffices. The second step joins the ends of the first $xy$ by a
three-edge path, making a square. Bipartiteness excludes internal
triangles. All port distances are at least one, so the preceding
count of attachment edges applies in both cases.

\newpage
\paragraph{All even orders.}
Let $L=\log_2 n$, $\ell=\lfloor L\rfloor$, $T=\lceil200L\rceil$ and
$M=1024\cdot2^{\max(g,8)}$. Use lengths $T,T,T,T+1$ and initial widths
$M$. Every width $m$ between $M$ and $n$ satisfies the length requirement,
since $3(1+\lceil60\ln m\rceil)+3\le180L+9\le T$.
The twelve tree vertices, eight removed roots and $r=\max(6-g,0)$
added pairs give total order $4+2r+2\sum_{j=1}^4 m_jt_j$.

We have $2^{34}(\ell+1)^2\le2^\ell\le n$ by induction from $\ell=64$.
For $g\ge8$ the girth hypothesis gives $2^{g+24}L\le n$.
Since $\ell+1\le2L$, this implies $8192(\ell+1)M\le n$.
For $g<8$ the same inequality follows from the bound on $2^\ell$.
Using $T\le200(\ell+1)$ gives
\[
    8M(4T+1)\le n,\qquad 32T^2\le n.
\]
Consequently $R=n/2-2-r-M(4T+1)\ge T^2$.
Take $b=R\bmod T$ and $a=\lfloor R/T\rfloor-b$. Since $b<T$, we have
$a\ge0$ and $R=aT+b(T+1)$. In order $B_0,D_0,B_1,D_1$ take widths
$M+a,M,M,M+b$. Each is below $n$, and the resulting order is
exactly $n$. Lemma~\ref{assembly} finishes the proof.
\end{proof}

\section{Formal proofs and independent checks}
Both theorems and the corollary are proved in \texttt{Infinite/Main.lean}.
Their only hypotheses are the numerical conditions on page one.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{main}, prescribed girth and order & \texttt{Cubic.prescribed\_girth}\\
Theorem~\ref{small}, girth eight & \texttt{Cubic.girth\_eight}\\
Every $g\ge4$ at order $2^{2(g+32)}$ & \texttt{Cubic.every\_girth}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The graph statement.}
A list of $n$ distinct vertices specifies the vertex set. Every edge
has both endpoints on the list. Loops, repetitions and reversed
duplicates are excluded, and every vertex has degree three.
A cycle lists at least three distinct vertices with consecutive
adjacencies and a closing edge. Lean proves that the minimum length
is attained and equals $g$. No cycle permutes the full list, and for
each vertex a cycle permutes the list with that vertex erased. The
edge list can stay unchanged since the erased vertex never occurs
in that cyclic order.

\paragraph{From edge selections to cycles.}
Internally, connectivity means that every Boolean function constant
along the selected edges is constant on the required vertices.
A Hamiltonian cycle gives a connected spanning selection of degree
two. Conversely, extract a cycle from such a selection. Its vertices
have both incident edges accounted for, so connectivity forces it to
span. For girth, minimise the size of a nonempty selection with every
degree even. Each cycle is such a selection and each such selection
contains a cycle. The lower bound also rules out loops and repeated
edges, which would give even selections of size one or two. Lean proves
these conversions on the same vertex and edge lists.

\paragraph{How a cover is certified.}
In a piece the requested endpoints have degree one in the selection,
other surviving vertices have degree two and a deleted vertex has
degree zero. Every Boolean function constant along selected edges
must agree at each requested pair. Also, every surviving vertex must
take the value of some endpoint. The first test forces each pair
into one component. The second excludes a separate circuit, by
taking its indicator function. These local facts let us replace each
path by its two ends when checking connectivity of the assembly.

\newpage
\paragraph{The port bounds used in Lean.}
The first condition in \texttt{Piece.Bound} is internal girth at least $g$.
An open trace is a selection of $\ell$ internal edges whose odd-degree
vertices form a nonempty set $S$ of ports, identified by number.
Every such trace must satisfy $|S|\ge2$ and
\[
  g\le\ell+5,\qquad g\le2\ell+4,\qquad
  g\le\ell+4\ \text{ if } S=\{0,2\}\text{ or }\{1,3\}.
\]
Lean checks the external edge sets in \wiring{}. An even selection
using any external edges uses at least four. Five or more suffice
by the first inequality. With four, either one trace has ends $02$
or $13$, or two pieces have open traces. In the latter case add their
second inequalities and divide by two. For equality $D_0$ supplies
an internal cycle or a trace on $\{0,2\}$ of length $g-4$ closed through
row zero.

\paragraph{The obstruction and deletion paths.}
Lean projects a spanning cycle to twenty labels, two per piece and
one per tree vertex. A case split rules out the degree, balance and
connectivity conditions. For each deletion label Lean fixes edges
and pairings that give one cycle, avoiding the switches of
Section~\ref{four}. The $34$ expansion cases cover six intact requests,
$26$ outer deletions and two inner deletion colours.

\paragraph{The labelled graph.}
The theorem \texttt{Eight.hypohamiltonian124} in the separate
build of \texttt{cert/Bridge.lean} uses adjacency lists and the same
twenty-label obstruction. Lean checks all $124$ deletion cycles and
deduces the girth bound from the absence of short nonbacktracking returns.

Python checks the relabelling from the catalogue assembly to the
labelled graph using \texttt{core/to\_q124.txt}. It verifies the deletion
cycles directly and checks girth by shortest paths with one edge removed.
For a second obstruction, join each pair of colour labels by an extra
edge. A spanning cycle would induce a $2$-factor by using that edge
exactly when one attachment of each colour was used. Python enumerates
the $36$ perfect matchings. Every complementary factor stays disconnected
after merging the colour pairs.

\paragraph{Scope and provenance.}
A clean Lean 4.24.0 build and a second kernel pass report only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} for
both families. The generator covers girth eight. The assembly lower
bound is a written argument. The \href{https://github.com/macklpgr/cubic-hypohamiltonian/releases/tag/v2}{proof files and replay instructions} accompany this version.

We obtained \wiring{} by contracting a matching in Thomassen's
$24$-vertex graph \cite{thomassen,hog} and simplifying two squares.
OpenAI Codex generated the constructions, proofs, code and draft
under the author's direction. Claude Fable, Claude Opus and Gemini
Neon reviewed the draft and Lean sources. No human verification is claimed.

\end{document}